\documentclass[11pt]{amsart}

\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Nge}[1]{N_{\ge #1}}
\newcommand{\rc}{\operatorname{rc}}
\newcommand{\pool}{\overline N}
\title[Upper bounds for regular induced subgraphs]{Upper bounds for Ramsey numbers of regular induced subgraphs, with verified certificates}

\author{Arthur Freitas Ramos}
\address{Microsoft Corporation}
\email{arfreita@microsoft.com}
\thanks{Corresponding author: Arthur Freitas Ramos.}

\author{David Barros Hulak}
\address{Independent Researcher}

\author{Ruy J. G. B. de Queiroz}
\address{Centro de Informática, Universidade Federal de Pernambuco, Recife, Brazil}

\date{December 3, 2026}

\begin{document}

\begin{abstract}
Let $\Nge{k}$ be the least $n$ such that every graph on $n$ vertices contains a regular induced subgraph on at least $k$ vertices. Dyson and McKay recently determined $\Nge{5}=17$ and proved $\Nge{6}\ge 21$ and $\Nge{7}\ge 30$. We prove $\Nge{6}\le 35$ and $\Nge{7}\le 106$. The proofs combine sharp local lemmas about the common non-neighbourhoods of small cliques with sum-of-squares certificates over eight-vertex windows, in the style of flag algebras. Each certificate is an explicit integer object checked in exact arithmetic by a standalone program. The combinatorial identities that make the certificates sound are formalized in Lean~4. As a consequence, the guaranteed regular order exceeds the guaranteed clique-or-independent-set order at every $n$ with $7\le n\le 101$ or $106\le n\le 204$, and by at least two for $35\le n\le 42$. These are finite data points on Erdős's question whether this difference tends to infinity. For the four orders $102\le n\le 105$ left open, we show that a graph of order at least $102$ with no regular induced subgraph on seven vertices contains at least $65$ triangles, counted in the graph and its complement, each having exactly fifteen common non-neighbours. We also show that a four-clique has at most $17$ common neighbours at regular cap six, which is sharp, and we show that pure sums of squares of low-order local tests, without auxiliary structural bounds, cannot settle Erdős's questions on windows of linear order.
\end{abstract}

\maketitle

\section{Introduction}

A graph is \emph{regular} if all its vertices have the same degree. Cliques and independent sets are regular, so Ramsey's theorem guarantees regular induced subgraphs of logarithmic order in every graph. Erdős, Fajtlowicz and Staton asked whether much more is true \cite{ChungGraham,ErdosProblems82}. Write $f(n)$ for the largest $k$ such that every graph on $n$ vertices contains a regular induced subgraph on at least $k$ vertices, and $t(n)$ for the largest $k$ with $R(k,k)\le n$. Trivially $f(n)\ge t(n)$. They asked whether $f(n)/\log n\to\infty$. A weaker question, also due to Erdős, asks whether $f(n)-t(n)\to\infty$ \cite{ChungGraham,DysonMcKay}. Both questions are open. In the other direction, Alon, Krivelevich and Sudakov \cite{AKS} showed that $f(n)$ is at most $n^{1/2}$ times a polylogarithmic factor, and Dyson and McKay \cite{DysonMcKay} improved this to $\Nge{k}\ge((2e)^{-1}-o(1))k^2$, that is, $f(n)\le(\sqrt{2e}+o(1))\sqrt n$.

The inverse function is
\[
\Nge{k}=\min\{n:\ \text{every $n$-vertex graph has a regular induced subgraph on $\ge k$ vertices}\}.
\]
Thus $f(n)\ge k$ if and only if $n\ge\Nge{k}$. For a graph $G$ let $\rc(G)$, the \emph{regular cap}, be the largest order of a regular induced subgraph. Write $L_r=\Nge{r+1}-1$ for the largest order of a graph $G$ with $\rc(G)\le r$.

The small values are known up to $k=4$: $\Nge{3}=5$ and $\Nge{4}=7$. Dyson and McKay \cite{DysonMcKay} recently determined $\Nge{5}=17$ by computer enumeration. They found $954$ graphs of order $16$ with regular cap four and constructed graphs of order $20$ with regular cap five. They also proved $\Nge{6}\ge 21$ and $\Nge{7}\ge 30$, and left the exact values of $\Nge{6}$ and $\Nge{7}$ open. We are not aware of any upper bound on $\Nge{6}$ or $\Nge{7}$ in the literature better than $\Nge{k}\le R(k,k)$.

\subsection{Main results}

\begin{theorem}\label{thm:six}
Every graph on $35$ vertices contains a regular induced subgraph on at least six vertices. Hence $21\le\Nge{6}\le 35$, or equivalently $20\le L_5\le 34$.
\end{theorem}

\begin{theorem}\label{thm:seven}
Every graph on $106$ vertices contains a regular induced subgraph on at least seven vertices. Hence $30\le\Nge{7}\le 106$, or equivalently $29\le L_6\le 105$.
\end{theorem}

The lower bounds are due to Dyson and McKay, while both upper bounds are computer-assisted: each reduces to the sign of an explicit integer certificate evaluated on all graphs of a fixed small order with regular cap at most $r$ (see Section~\ref{sec:method} for the general framework and Sections~\ref{sec:six}--\ref{sec:seven} for the specific certificates). The proofs also rely on local structural lemmas of independent interest, including the following three sharp bounds at cap six.

\begin{theorem}\label{thm:pools}
Let $G$ be a graph with $\rc(G)\le 6$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $T$ is a triangle of $G$, at most fifteen vertices of $G$ are non-adjacent to every vertex of $T$. Equality holds in graphs of order $18$. In case of equality, these fifteen vertices contain a six-clique $C$ and, disjoint from $C$, an independent five-set that extends to an independent six-set by any vertex of $T$.
\item If $Q$ is a four-clique of $G$, at most eleven vertices of $G$ are non-adjacent to every vertex of $Q$. Equality holds in a graph of order $15$.
\item If $Q$ is a four-clique of $G$, then $Q$ has at most seventeen common neighbours. Equality holds in a graph of order $21$. Equivalently, every triangle-free graph on $18$ vertices has a regular induced subgraph on at least seven vertices.
\end{enumerate}
\end{theorem}

Combining Theorems~\ref{thm:six} and~\ref{thm:seven} with classical Ramsey constructions gives the following finite evidence on Erdős's weaker question.

\begin{corollary}\label{cor:gap}
The difference $f(n)-t(n)$ is
\begin{enumerate}[label=\textup{(\roman*)}]
\item at least one for every $n$ with $7\le n\le 101$ or $106\le n\le 204$;
\item at least two for every $n$ with $35\le n\le 42$;
\item exactly two at $n=17$, and exactly one at $n=18,19,20$.
\end{enumerate}
\end{corollary}

For $7\le n\le 204$, the only orders at which the difference might vanish are $102\le n\le 105$. A zero there needs both $R(6,6)\le n$ and a graph on $n$ vertices with regular cap six. We cannot exclude the latter, but such a graph would be very constrained.

\begin{theorem}\label{thm:window}
Call a triangle of $G$ \emph{sharp} if exactly fifteen vertices miss all three of its vertices, and call an independent triple sharp if it is a sharp triangle of $\overline G$. Every graph $G$ of order $n\in\{102,103,104,105\}$ with $\rc(G)\le 6$ has at least $65$, $79$, $96$, $116$ sharp triangles and independent triples in total, respectively. Distinct ones have distinct sets of fifteen common non-neighbours. At order $104$ two of them are vertex-disjoint, and at order $105$ at least two vertices each lie in four or more of them. Consequently, every graph on at least $102$ vertices with no six-clique disjoint from an independent six-set has a regular induced subgraph on seven vertices.
\end{theorem}

We also show that a putative witness for $R(6,6)>102$ must replace at least eight vertices of the Paley graph of order $101$ (Proposition~\ref{prop:paley}). We give an explicit obstruction to closing the window with the root-invariant part of our certificate family (Proposition~\ref{prop:obstruction}). Finally, we show that pure sums of squares of low-order tests, without auxiliary marked bounds, cannot decide Erdős's questions on windows of linear order (Theorem~\ref{thm:limits}), and that at the critical rate $N=2^{r/2+o(r)}$ this persists for single-vertex tails even with roots somewhat larger than the cap (Theorem~\ref{thm:critical}).

\subsection{Verification}
Every certificate is an integer object checked by a standalone C++ program in exact (GMP) arithmetic, independently of the numerical search that produced it. The certificates for Theorems~\ref{thm:six} and~\ref{thm:seven} replay in under two and three minutes respectively on one core. We cross-checked the verifier's enumeration of the admissible local graphs against an independent enumeration using \texttt{geng} from nauty~\cite{nauty} (Section~\ref{sec:verification}). Lean~4 formalizes, for arbitrary finite supports and signed rational weights, the combinatorial identities that turn a negative certificate into a proof. It also formalizes the local lemmas, the sharp examples, and the Ramsey constructions behind Corollary~\ref{cor:gap}. Section~\ref{sec:verification} lists what is checked where, and the data are archived at \cite{Zenodo}.

\subsection{Organization}
Section~\ref{sec:local} proves the local lemmas. Section~\ref{sec:method} develops the certificate framework. Sections~\ref{sec:six} and~\ref{sec:seven} prove Theorems~\ref{thm:six} and~\ref{thm:seven}. Section~\ref{sec:gap} proves Corollary~\ref{cor:gap}. Section~\ref{sec:window} studies the window $102\le n\le 105$, and Section~\ref{sec:limits} studies the limits of the method. Appendix~\ref{app:graphs} lists the explicit graphs and Appendix~\ref{app:formats} the certificate formats.

\section{Local lemmas}\label{sec:local}

All graphs are finite and simple. For $S\subseteq V(G)$ let $\pool(S)$, the \emph{pool} of $S$, be the set of vertices outside $S$ with no neighbour in $S$. We write $\alpha$ for the independence number, $\omega$ for the clique number, and $\mu$ for the induced matching number, the largest number of edges forming an induced matching. Note that $\rc(\overline G)=\rc(G)$ and that $\rc$ is monotone under taking induced subgraphs.

\begin{lemma}[Extension]\label{lem:extension}
If $S$ and $X$ induce $d$-regular graphs and $X\subseteq\pool(S)$, then $S\cup X$ induces a $d$-regular graph. In particular, if $\rc(G)\le r$ and $S$ induces a $d$-regular graph, then every $d$-regular induced subgraph of $G[\pool(S)]$ has at most $r-|S|$ vertices.
\end{lemma}

\begin{proof}
There are no edges between $S$ and $X$.
\end{proof}

We mostly apply Lemma~\ref{lem:extension} with $S$ a subset of a marked clique. A $d$-regular set in the pool of a clique of order at least $d+1$ extends by $d+1$ of the clique's vertices.

\begin{lemma}[Forest bound]\label{lem:forest}
Every forest $F$ satisfies $|V(F)|\le\alpha(F)+2\mu(F)$.
\end{lemma}

\begin{proof}
Induct on $|V(F)|$. If $F$ has no edges, then $|V(F)|=\alpha(F)$. Otherwise take a longest path $v_0v_1\cdots v_\ell$ in a component with an edge. Then $v_0$ is a leaf, and every neighbour of $v_1$ other than $v_2$ is a leaf. Let $L\ni v_0$ be the set of these leaves and let $X=L\cup\{v_1\}$, adding $v_2$ if $\ell\ge 2$. Put $F'=F-X$. The vertices of $L$ have no neighbours in $F'$, so $\alpha(F)\ge\alpha(F')+|L|$. All neighbours of $v_0$ and $v_1$ lie in $X$, so $\mu(F)\ge\mu(F')+1$. By induction,
\[
|V(F)|\le|V(F')|+|L|+2\le\alpha(F')+2\mu(F')+|L|+2\le\alpha(F)+2\mu(F).\qedhere
\]
\end{proof}

\begin{lemma}[Equality in the forest bound]\label{lem:foresteq}
Let $F$ be a forest with $\alpha(F)\le a$ and $\mu(F)\le m$, and suppose $|V(F)|=a+2m$. Then $\alpha(F)=a$ and $\mu(F)=m$, and no component of $F$ is a star with at least one edge.
\end{lemma}

\begin{proof}
The first assertion is immediate from Lemma~\ref{lem:forest}. Suppose a component $K$ is a star with $s\ge 1$ edges. Then $|K|=s+1$, $\alpha(K)=s$ and $\mu(K)=1$, so $|K|\le\alpha(K)+2\mu(K)-1$. Since $\alpha$ and $\mu$ are additive over components, applying Lemma~\ref{lem:forest} to $F-K$ gives $|V(F)|\le\alpha(F)+2\mu(F)-1$, a contradiction.
\end{proof}

\begin{lemma}[Clique transversal]\label{lem:transversal}
Let $H$ be a chordal graph in which any two vertex-disjoint triangles are joined by at least one edge. Then some clique of $H$ meets every triangle of $H$.
\end{lemma}

\begin{proof}
By Gavril's theorem \cite{Gavril}, $H$ is the intersection graph of a family of subtrees $\{T_v\}$ of a tree. For a triangle $xyz$ of $H$ the union $T_x\cup T_y\cup T_z$ is a subtree. Any two such unions intersect, because the two triangles share a vertex or contain adjacent vertices. By the Helly property of subtrees of a tree, some node lies in all of these unions. The vertices whose subtrees contain that node form a clique meeting every triangle. If $H$ has no triangle, take the empty clique.
\end{proof}

\begin{lemma}[Ramsey recursion under a cap]\label{lem:recursion}
For integers $a,b,m\ge 1$ say that $(a,b,m)$ \emph{holds at cap $r$} if every graph $G$ with $\rc(G)\le r$, $\omega(G)\le a$ and $\alpha(G)\le b$ has at most $m$ vertices. If $(a,b+1,p)$ and $(a+1,b,q)$ hold at cap $r$ and $p+q\ge r$, then $(a+1,b+1,p+q)$ holds at cap $r$.
\end{lemma}

\begin{proof}
Let $G$ have $\rc(G)\le r$, $\omega(G)\le a+1$ and $\alpha(G)\le b+1$, and suppose $|V(G)|\ge p+q+1$. Restrict to $p+q+1$ vertices. Each vertex $v$ has at most $p$ neighbours, since they induce a graph with $\omega\le a$ and $\alpha\le b+1$. It also has at most $q$ non-neighbours. So every vertex has exactly $p$ neighbours, and the restriction is regular on $p+q+1>r$ vertices, a contradiction.
\end{proof}

\begin{corollary}\label{cor:k4free}
At cap six, $K_4$-free graphs with independence number at most $4$, $5$, $6$ have at most $28$, $45$, $68$ vertices, respectively.
\end{corollary}

\begin{proof}
Start from $(2,3,8)$ and $(3,2,8)$, which hold since $R(3,4)=9$, and from $(1,b,b)$. Lemma~\ref{lem:recursion} gives successively $(2,4,12)$, $(2,5,17)$, $(2,6,23)$, $(3,3,16)$, $(3,4,28)$, $(3,5,45)$, $(3,6,68)$.
\end{proof}

\subsection{Pools at cap five}

\begin{lemma}\label{lem:cap5pools}
Let $\rc(G)\le 5$ and $S\subseteq V(G)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $S$ induces a triangle, then $|\pool(S)|\le 6$.
\item If $S$ induces $C_4$ or $C_5$, then $|\pool(S)|\le 5$.
\item If $S$ induces $2K_2$, then $|\pool(S)|\le 3$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $A=\pool(S)$. In (a) and (b), $S$ is an induced cycle. An induced cycle in $A$ would form with it a $2$-regular set on at least six vertices, so $A$ is a forest. An induced matching of two edges in $A$, together with an edge of $S$, is $1$-regular on six vertices, so $\mu(A)\le 1$. An independent set in $A$ extends by one vertex of a triangle, or by two non-adjacent vertices of $C_4$ or $C_5$. Hence $\alpha(A)\le 4$ in (a) and $\alpha(A)\le 3$ in (b), and Lemma~\ref{lem:forest} gives the bounds. In (c), an edge in $A$ would form with $S$ a $1$-regular set on six vertices. So $A$ is independent, and it extends by one endpoint of each marked edge.
\end{proof}

The next facts are computational. The edge bound is used in the certificate for Theorem~\ref{thm:six}.

\begin{proposition}\label{prop:cap5exact}
Let $\rc(G)\le 5$. A triangle has at most $13$ common neighbours, and an edge has at most $14$ common non-neighbours. Both bounds are attained. A graph containing a triangle with $13$ common neighbours or an edge with $14$ common non-neighbours has at most $18$ vertices, and one containing a triangle with $12$ common neighbours has at most $19$. These three host bounds are attained. If $|V(G)|\ge 28$, every triangle has at most ten common neighbours.
\end{proposition}

\begin{proof}
The common neighbours of a triangle induce a triangle-free graph $H$ with $\rc(H)\le 5$. Conversely, joining a triangle completely to any such $H$ gives a graph of cap at most five. Indeed, a regular induced set meeting the triangle contains a vertex adjacent to all its other vertices, so it is a clique, of order at most five. Similarly, the common non-neighbours of an edge induce a graph $H$ with $\rc(H)\le 5$, $\alpha(H)\le 4$ and $\mu(H)\le 1$, and adding a disjoint edge to any such $H$ preserves the cap. Both bounds are therefore maximum orders of hereditary classes. The program \texttt{pool-orders} enumerates both classes up to isomorphism by adding a vertex of maximum degree. It finds $327$, $6$, $0$ triangle-free graphs on $12$, $13$, $14$ vertices, and $54\,539$, $24$, $0$ graphs of the second class on $13$, $14$, $15$ vertices.

For the host bounds, fix the marked set and the pool and enumerate the possible adjacency patterns of an outside vertex that preserve the cap. Two outside vertices $x,y$ extend a subset $S$ of the fixed vertices to a $d$-regular set if and only if every vertex of $S$ of degree $d-2$, $d-1$, or $d$ in $G[S]$ sees both, exactly one, or neither of $x,y$, respectively, and each of $x,y$ has exactly $d-[xy\in E]$ neighbours in $S$. Lean proves this criterion. It decides, for every pair of patterns, which mutual adjacencies are allowed, and an exhaustive search over compatible pattern families gives the stated maxima. For the order-$28$ statement, the program considers all $1562$ triangle-free pools of order eleven. It bounds the multiplicity of each pattern, excludes repeated patterns case by case, and then excludes every family of fourteen distinct patterns in which every three patterns admit a choice of mutual edges preserving the cap.
\end{proof}

\subsection{Pools at cap six}

\begin{proof}[Proof of Theorem~\ref{thm:pools}\textup{(a)}]
Let $A=\pool(T)$. A $2$-regular induced subgraph of $A$ on at least four vertices would form with $T$ a $2$-regular set on at least seven vertices. Hence $G[A]$ has no induced cycle of length at least four, so it is chordal. Two vertex-disjoint triangles in $A$ with no edge between them would form with $T$ a $2$-regular set on nine vertices. By Lemma~\ref{lem:transversal} there is a clique $C\subseteq A$ meeting every triangle of $A$, and $|C|\le 6$. Then $A\setminus C$ is chordal and triangle-free, hence a forest. An independent set in $A$ extends by one vertex of $T$, so $\alpha(A)\le 5$. An induced matching extends by one edge of $T$, so $\mu(A)\le 2$. Lemma~\ref{lem:forest} gives $|A\setminus C|\le 9$, and so $|A|\le 15$.

If $|A|=15$, then $|C|=6$ and $B=A\setminus C$ has $\alpha(B)=5$, $\mu(B)=2$. A maximum independent set of $B$, together with any vertex of $T$, is an independent six-set disjoint from $C$.

Equality is attained by graphs $G_{18}$ and $G_{18}'$ on $18$ vertices (Appendix~\ref{app:graphs}): $T$ is anticomplete to a six-clique $C=C_1\cup C_2$ split into two triples, two disjoint induced paths $P_1,P_2$ on four vertices, and a vertex $z$, with $C_i$ complete to $P_i$. In $G_{18}$ the vertex $z$ is isolated. In $G_{18}'$ it is adjacent to an internal vertex of $P_2$ and to $C_2$. Lean checks $\rc(G_{18})=6$, and an exhaustive search confirms $\rc(G_{18}')=6$.
\end{proof}

\begin{lemma}[Sharp pools]\label{lem:sharpshape}
Let $\rc(G)\le 6$ and let $T$ be a sharp triangle with pool $A$. Let $C$ be the six-clique given by Theorem~\ref{thm:pools}\textup{(a)} and $B=A\setminus C$. Then $B$ contains two anticomplete induced paths on four vertices. The ninth vertex of $B$ is either isolated in $B$ or a leaf attached to an internal vertex of one of the paths.
\end{lemma}

\begin{proof}
Within $A$, independent sets have at most five vertices and induced matchings at most two edges. By Lemma~\ref{lem:foresteq}, $\alpha(B)=5$, $\mu(B)=2$ and no component of $B$ is a star with an edge. Let $D$ be a component of $B$ with an edge. Some $c\in C$ has no neighbour in $D$. Indeed, $G[C\cup D]$ is chordal, so for each $c\in C$ the set $N(c)\cap D$ induces a subtree of $D$, since a gap would close an induced cycle of length at least four. If every vertex of $C$ had a neighbour in $D$, these subtrees would pairwise intersect: for adjacent $c,c'$ with disjoint subtrees, a shortest path in $D$ between them would close an induced cycle of length at least four with $c$ and $c'$. By the Helly property, a common vertex would then extend $C$ to a seven-clique.

Suppose all components of $B$ other than $D$ were isolated vertices. Then a two-edge induced matching of $B$ lies inside $D$. If $c$ had a neighbour $w$ outside $D$, the edge $cw$ would extend this matching to three induced edges in $A$. If not, $c$ would extend a maximum independent set of $B$, which has five vertices, to six. Both are impossible, so $B$ has two components with edges. Neither is a star, so each contains an induced $P_4$. These two paths use eight of the nine vertices of $B$. The ninth vertex lies in one of the two components or is isolated. It has at most one neighbour on each path, since two would close a cycle. A neighbour at an endpoint of a path would create an induced $P_5$, whose two end edges together with an edge of the other path form an induced matching of three edges.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pools}\textup{(b)}]
Let $A=\pool(Q)$. By Lemma~\ref{lem:extension}, $\alpha(A)\le 5$, using one vertex of $Q$, and $\mu(A)\le 2$, using one edge. Moreover $A$ has no $K_4$, since two anticomplete four-cliques form a $3$-regular eight-set. Using a triangle of $Q$, $A$ has no $2$-regular induced subgraph on four or more vertices, and two of its triangles cannot be vertex-disjoint and anticomplete. As before, $G[A]$ is chordal. Lemma~\ref{lem:transversal} gives a clique $C$ meeting every triangle, with $|C|\le 3$. Then $B=A\setminus C$ is a forest with $|B|\le 5+2\cdot 2=9$, and $|A|\le 12$.

Suppose $|A|=12$. Then $|C|=3$ and $|B|=9$. The argument of Lemma~\ref{lem:sharpshape} applies verbatim, with $K_4$-freeness of $A$ in place of the bound $\omega\le 6$. It shows that $B$ consists of two anticomplete induced paths $P,P'$ on four vertices and a ninth vertex $z$, which is isolated or attached to an internal vertex of one path. In either case the leaves and isolated vertices of $B$ form an independent set $I$ of five vertices. Each $c\in C$ has a neighbour in $I$, since otherwise $I\cup\{c\}$ would be an independent six-set in $A$. Let $z_c\in I$ be such a neighbour.

Fix $c\in C$. In each tree component of $B$, the neighbours of $c$ form a subpath, since a gap would close an induced cycle of length at least four. Suppose that on each of $P,P'$, the vertex $c$ misses at least one end of the central edge. Then on each path the neighbours of $c$ lie on one side of the central edge, and the edge from the other central vertex to its end leaf avoids $N(c)$. These two edges together with $cz_c$ form an induced matching of three edges in $A$, a contradiction. A case check confirms that the leaf edges and $cz_c$ are pairwise anticomplete. It is formalized in Lean as a kernel-checked analysis of $35$ partial adjacency patterns. Hence every $c\in C$ is adjacent to both ends of the central edge of $P$ or of $P'$. By pigeonhole, two vertices of $C$ are complete to the same central edge, and with it they form a $K_4$ in $A$, a contradiction. So $|A|\le 11$.

The $15$-vertex graph $G_{15}$ of Appendix~\ref{app:graphs} has a four-clique whose pool has eleven vertices. Lean checks $\rc(G_{15})=6$.
\end{proof}

\begin{corollary}\label{cor:sharpnbr}
If $\rc(G)\le 6$ and a triangle $T$ has pool $A$ of order fifteen, then every vertex adjacent to all of $T$ has at least four neighbours in $A$.
\end{corollary}

\begin{proof}
Such a vertex $v$ forms a four-clique with $T$, and $A\setminus N(v)\subseteq\pool(T\cup\{v\})$, which has at most eleven vertices.
\end{proof}

\subsection{Common neighbours of a four-clique}

\begin{lemma}\label{lem:cliquejoin}
Let $K$ be a clique on $k\le r$ vertices and $H$ a graph. The join $K\vee H$ has $\rc(K\vee H)\le r$ if and only if $\rc(H)\le r$ and every clique of $H$ has at most $r-k$ vertices.
\end{lemma}

\begin{proof}
A regular induced set $S$ of the join that meets $K$ contains a vertex adjacent to all other vertices of $S$, so $S$ is a clique. Hence the regular induced sets of the join are those of $H$ and the cliques meeting $K$, which have at most $k+\omega(H)$ vertices.
\end{proof}

At cap six, the common neighbourhood of a four-clique $Q$ is triangle-free, since a triangle there would complete $Q$ to a seven-clique. By Lemma~\ref{lem:cliquejoin} with $k=4$, Theorem~\ref{thm:pools}(c) is therefore equivalent to the statement that a triangle-free graph with $\rc\le 6$ has at most seventeen vertices. Such a graph has $\alpha\le 6$, since seven independent vertices form a $0$-regular set.

\begin{proposition}\label{prop:trianglefree}
At cap six, the maximum order of a triangle-free graph with independence number at most $a$ is $2,5,8,12,15,17$ for $a=1,\dots,6$.
\end{proposition}

\begin{proof}
The program \texttt{triangle-free-six} first enumerates all triangle-free graphs with $\rc\le 6$ and $\alpha\le 5$. It adds one vertex at a time whose neighbourhood is independent and whose non-neighbourhood has $\alpha\le 4$, tries every neighbourhood that makes the new vertex one of maximum degree, and rejects every extension creating a regular set on at least seven vertices. Deleting a maximum-degree vertex shows that every isomorphism class is generated. The regular-set test and canonical labelling are shared with \texttt{pool-orders}. There are $30\,530$, $14\,467$, $496$ and $5$ classes on $12$, $13$, $14$ and $15$ vertices and none on $16$. The program also reports the maxima for $a\le 4$.

Now suppose a triangle-free graph $G$ with $\rc(G)\le 6$ has eighteen vertices. Every neighbourhood is independent, so every degree is at most six. If all degrees were six, $G$ would itself be regular. So a vertex $v$ of minimum degree has degree $d\le 5$. Its $17-d$ non-neighbours induce a triangle-free graph with $\alpha\le 5$, so $d\ge 2$ and that graph is one of the catalogued classes on $12$ to $15$ vertices. The neighbours of $v$ are pairwise non-adjacent, and each has between $d-1$ and five neighbours among the non-neighbours of $v$. The program tries their neighbourhoods as multisets, checking every new regular set as each vertex is attached, and no base extends. Deletion excludes larger orders. Lean checks the minimum-degree reduction.

For the lower bounds, the graph $H_{17}$ of Appendix~\ref{app:graphs} is triangle-free with $\rc(H_{17})=6$ and $\alpha(H_{17})=6$. The smaller values are attained by members of the catalogue.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pools}\textup{(c)}]
The common neighbourhood of $Q$ is triangle-free with cap at most six, so Proposition~\ref{prop:trianglefree} bounds it by seventeen. The join $G_{21}=K_4\vee H_{17}$ has $\rc(G_{21})=6$ by Lemma~\ref{lem:cliquejoin}, since $\omega(H_{17})=2$. Lean checks the join criterion and the graph $G_{21}$.
\end{proof}

\begin{corollary}\label{cor:k4freesharp}
At cap six, $K_4$-free graphs with independence number at most $5$ and $6$ have at most $43$ and $60$ vertices, respectively.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:trianglefree} gives $(2,5,15)$ and $(2,6,17)$. With $(3,4,28)$ from Corollary~\ref{cor:k4free}, Lemma~\ref{lem:recursion} gives $(3,5,43)$ and then $(3,6,60)$.
\end{proof}

\section{Local certificates}\label{sec:method}

Fix $r$ and a host order $N$. A graph is \emph{admissible} if its regular cap is at most $r$. Induced subgraphs and complements of admissible graphs are admissible. We construct a rational \emph{local score} $a(W)$ on admissible graphs $W$ of order $m$, depending only on the isomorphism type of $W$, such that
\begin{equation}\label{eq:sound}
\sum_{W\in\binom{V(G)}{m}}a(G[W])\ \ge\ 0\qquad\text{for every admissible $G$ of order $N$.}
\end{equation}
If moreover $a(W)<0$ for every admissible $W$ on $m$ vertices, then no admissible graph of order $N$ exists, and $L_r<N$. The construction follows the spirit of flag algebras \cite{Razborov}, but we work directly with integer coefficients at a fixed host order. The score is a nonnegative combination of terms of two kinds, \emph{squares} and \emph{marked terms}. Each kind satisfies~\eqref{eq:sound} on its own. Every term comes with its image under complementation, so $a(W)=a(\overline W)$.

\subsection{Squares}

A \emph{root type} is a labelled graph $\rho$ on $\{1,\dots,t\}$. A \emph{flag} of tail order $\ell$ is a graph on $t+\ell$ vertices extending $\rho$, in which the $\ell$ tail vertices are unlabelled. A \emph{test} is a function $\phi$ from flags to $\mathbb Z$. In a host $G$, for every injective map $R:[t]\to V(G)$ realizing $\rho$, put
\[
\Phi_G(R)=\sum_{P\in\binom{V(G)\setminus R}{\ell}}\phi\bigl(G[R\cup P]\bigr).
\]
Then $\sum_R\Phi_G(R)^2\ge 0$. Expanding the square gives a sum over ordered pairs $(P,Q)$ of tails. If $|P\cap Q|=j$, the triple $(R,P,Q)$ occupies $u_j=t+2\ell-j$ vertices.

\begin{lemma}[Sampling identity]\label{lem:sampling}
Let $s\le m\le N$. A fixed configuration on $u\le s$ vertices of an $N$-vertex host lies in exactly $\binom{N-u}{m-u}\binom{m-u}{s-u}$ pairs $(W,S)$ with $S\subseteq W$, $|S|=s$ and $|W|=m$. Consequently, suppose the local score evaluates $\phi(P)\phi(Q)$ on every $s$-subset of $W$, with weight $w_j$ when $|P\cap Q|=j$, and suppose
\[
w_j\binom{N-u_j}{m-u_j}\binom{m-u_j}{s-u_j}=\lambda
\]
is positive and independent of $j$. Then the sum of these contributions over all $m$-sets is $\lambda\sum_R\Phi_G(R)^2\ge 0$.
\end{lemma}

\begin{proof}
Choose the $m-u$ further vertices of $W$, and then the $s-u$ further vertices of $S$ among them.
\end{proof}

Tests sharing a root type and tail order form a \emph{block}. The certificate lists for each block a set of integer vectors $(\phi(P))_P$, indexed by the orbits of flags under automorphisms of the root and permutations of the tail. The verifier recomputes the orbits, checks the condition of Lemma~\ref{lem:sampling} in integers, and evaluates the block's Gram form on every admissible window. Besides these root-invariant blocks, the cap-six certificate uses \emph{ordered} blocks. They have four labelled root vertices and two unordered tail vertices. Each flag records the two four-bit neighbourhoods of the tail vertices in increasing order, followed by the edge bit between them. This gives $272$ flag types.

\subsection{Marked terms}

Let $R$ be a set of $m-1$ vertices containing a distinguished subset $S$, and let $P(S)$ be a set of vertices outside $S$ defined by their adjacencies to $S$, for instance the pool $\pool(S)$. Suppose $|P(S)|\le B$ in every admissible host whenever $G[S]$ is of a given isomorphism type. Let $u=|R\cap P(S)|$. For each $x\notin R$, the window $R\cup\{x\}$ receives the term
\begin{equation}\label{eq:marked}
B-u-(N-m+1)\,\mathbf 1[x\in P(S)].
\end{equation}

\begin{lemma}\label{lem:marked}
For fixed $(R,S)$, the terms~\eqref{eq:marked} summed over $x\notin R$ equal $(N-m+1)\bigl(B-|P(S)|\bigr)\ge 0$.
\end{lemma}

\begin{proof}
There are $N-m+1$ choices of $x$, of which $|P(S)|-u$ lie in $P(S)$.
\end{proof}

Each marked root receives a nonnegative weight depending only on the isomorphism type of $(G[R],S)$, averaged over relabellings, and~\eqref{eq:sound} is preserved. The local lemmas of Section~\ref{sec:local} enter through these terms.

\subsection{Larger windows}

When no eight-vertex score is negative on all admissible graphs, we pass to larger windows. For $U\subseteq V(G)$ with $|U|\ge m$ put $A(U)=\sum_{S\in\binom Um}a(G[S])$.

\begin{lemma}[Deletion identity]\label{lem:deletion}
If $|U|>m$, then $\sum_{v\in U}A(U\setminus\{v\})=(|U|-m)A(U)$. Hence if $A(U)\ge 0$, then $A(U\setminus\{v\})\ge 0$ for some $v\in U$.
\end{lemma}

\begin{proof}
Each $m$-set $S\subseteq U$ is counted once for each $v\in U\setminus S$.
\end{proof}

If~\eqref{eq:sound} holds and $G$ is admissible of order $N$, then $A(V(G))\ge 0$. Repeated deletion yields, for each $m\le M\le N$, an admissible induced subgraph $W$ on $M$ vertices with $A(W)\ge 0$, and these form a chain under one-vertex deletion. It therefore suffices to enumerate the admissible $M$-vertex graphs with $A\ge 0$, as one-vertex extensions of the nonnegative classes on $M-1$ vertices, and to find none at some $M$.

\section{Proof of Theorem~\ref{thm:six}}\label{sec:six}

Take $r=5$, $N=35$ and $m=8$. Up to isomorphism, the admissible graphs on $1,\dots,8$ vertices number $1,2,4,11,34,148,960,10\,390$. The verifier generates them by vertex extension and identifies isomorphic graphs canonically, permuting vertices within degree classes. The certificate \texttt{cap-five-35.txt} has three ingredients.

\begin{enumerate}[label=(\arabic*)]
\item \emph{Squares.} There are $74$ blocks with $354$ integer vectors. One block has a two-vertex root and three-vertex tails, six have four-vertex roots and two-vertex tails, and $67$ have six-vertex roots and single-vertex tails.

\item \emph{Pattern bounds.} There are $32$ marked terms on seven-vertex roots. Each marks a set $S$ of $k$ root vertices and bounds by $B$ the set $P(S)$ of vertices adjacent to a prescribed $j$ of them and to none of the other $k-j$. The types used are listed in Table~\ref{tab:patterns}. The verifier proves each bound by generating every admissible graph $H$ on $B+1$ vertices. For each such $H$ it exhibits a regular induced subgraph $X\subseteq H$ and a subset $Y\subseteq S$ such that, given the prescribed adjacencies between $P(S)$ and $S$ and the type of $G[S]$, the set $X\cup Y$ induces a regular graph on at least six vertices.

\item \emph{Signed edge-pool tests.} Fix an edge $e$, let $A=\pool(e)$ and $a=|A|$, and mark $u\le 2$ further vertices outside $e\cup A$ forming a prescribed root. Complete the marked root to an eight-set by $\ell=6-u$ vertices, $b$ of them in $A$. Add $f(b,H)$ for every induced copy, in the sampled part of the pool, of every graph $H$ on at most five vertices, including the empty graph. Over all completions of a fixed marked root, the total is
\[
\sum_{b,H}f(b,H)\,c_H(A)\binom{a-h}{b-h}\binom{N-2-u-a}{\ell-b},
\]
where $h=|H|\le b\le a$ and $c_H(A)$ counts the induced copies of $H$ in $G[A]$. Lean proves this multiplicity formula for arbitrary disjoint finite sets with signed integer weights. The pool $A$ is an admissible graph with $\alpha\le 4$ and $\mu\le 1$, so $a\le 14$ by Proposition~\ref{prop:cap5exact}. The verifier enumerates every such graph, including the empty one, and checks in integers that the total is nonnegative for each of the three tests. The certificate has one row of $53$ integers per value of $b$, one entry for each graph on at most five vertices.
\end{enumerate}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}ccccc@{}}
\toprule
$k=|S|$ & prescribed $j$ & bound $B$ & terms & reason \\
\midrule
$3$ & $0$ or $3$ & $6$ & $9+9$ & Lemma~\ref{lem:cap5pools}(a) and complement \\
$4$ & $0$ or $4$ & $5$ & $4+4$ & generated \\
$5$ & $0$ or $5$ & $4$ & $1+1$ & generated \\
$6$ & $0,2,4,6$ & $2,1,1,2$ & $1+1+1+1$ & generated \\
\bottomrule
\end{tabular}
\caption{Pattern bounds in the certificate for Theorem~\ref{thm:six}.}\label{tab:patterns}
\end{table}

The verifier evaluates the score on each of the $10\,390$ admissible eight-vertex graphs, in the graph and in its complement. The maximum is
\[
-\frac{673\,381\,371\,839}{431\,520}<0.
\]
For an admissible graph on $35$ vertices, the sum of the score over all eight-subsets would be nonnegative by Lemmas~\ref{lem:sampling} and~\ref{lem:marked} and the edge-pool identity. This contradiction proves Theorem~\ref{thm:six}.\qed

\begin{remark}
Two earlier certificates are included in the archive. Using only squares and the three bounds of Lemma~\ref{lem:cap5pools}, \texttt{cap-five.txt} already proves $L_5\le 35$, with maximum score $-7\,138\,328\,768\,849/2\,782\,560$. Tightening the triangle budget from six to five, \texttt{cap-five-sharp-35.txt} shows that an admissible graph on $35$ vertices would contain at least two triangles or independent triples with six common non-neighbours, each pool being a double star plus isolated vertices of one of four explicit shapes; those structural restrictions guided the search for the final certificate.
\end{remark}

\section{Proof of Theorem~\ref{thm:seven}}\label{sec:seven}

Take $r=6$, $N=106$ and $m=8$. The admissible graphs on $1,\dots,8$ vertices number $1,2,4,11,34,156,1038,12\,226$. The certificate \texttt{cap-six.txt} has $92$ blocks with $1696$ integer vectors. One block has an empty root and four-vertex tails, one a two-vertex root, six have four-vertex roots and two-vertex tails, $78$ have six-vertex roots and single-vertex tails, and six are ordered blocks. The certificate also has $369$ marked triangle terms.

A marked triangle term uses a seven-vertex root $R$ with a homogeneous triple $T\subseteq R$. A vertex outside $T$ \emph{matches} $T$ if it misses all of $T$ when $T$ is a triangle, or sees all of $T$ when $T$ is independent. By Theorem~\ref{thm:pools}(a), applied to $G$ or $\overline G$, at most fifteen vertices match. So the term $15-u-(N-7)\mathbf 1[x\text{ matches }T]$ is valid in the sense of Lemma~\ref{lem:marked}. Its weight depends only on the isomorphism type of $(G[R],T)$, and the verifier expands all reorderings of $T$ and of $R\setminus T$.

At $N=106$ the eight-vertex score is not negative everywhere: $3902$ admissible classes have nonnegative score. The verifier therefore applies Lemma~\ref{lem:deletion} up to $M=11$. It extends each nonnegative class by every possible neighbourhood of a new vertex, discards extensions with regular cap above six, and adds the scores of the new eight-sets. The numbers of nonnegative admissible classes on $8,9,10,11$ vertices are
\[
3902,\quad 8291,\quad 612,\quad 0.
\]
Isomorphic graphs have equal scores, so one representative per class suffices. An admissible graph on $106$ vertices would contain an eleven-vertex induced subgraph with $A\ge 0$, and none exists. This proves Theorem~\ref{thm:seven}.\qed

\section{The additive gap at small orders}\label{sec:gap}

\begin{proof}[Proof of Corollary~\ref{cor:gap}]
We use four classical lower bounds for diagonal Ramsey numbers, each witnessed by an explicit graph that we verify in Lean.
\begin{itemize}
\item The Paley graph of order $17$ has no homogeneous four-set, so $t(n)\le 3$ for $n\le 17$.
\item Exoo's graph on $42$ vertices \cite{Exoo,McKayRamsey} has no homogeneous five-set, so $t(n)\le 4$ for $n\le 42$.
\item The Paley graph $P_{101}$ has no homogeneous six-set \cite{Kalbfleisch}, so $t(n)\le 5$ for $n\le 101$.
\item The Mathon--Shearer graph on $204$ vertices \cite{Mathon,Shearer} has no homogeneous seven-set, so $t(n)\le 6$ for $n\le 204$. Its vertex set is $(\mathbb F_{101}\cup\{\infty\})\times\{0,1\}$. For distinct points $x,y$, the vertices $(x,\epsilon)$ and $(y,\delta)$ are adjacent if and only if $\pi(x,y)\oplus\epsilon\oplus\delta=1$, where $\pi$ is the Paley adjacency on finite points and $\pi(\infty,\cdot)=0$. The two vertices above a point are non-adjacent, and they have opposite adjacencies to every other vertex, so a homogeneous seven-set uses seven distinct points. Translate one of them to $0$ and apply $x\mapsto 1/x$, which sends it to infinity. Write $\chi$ for the quadratic character, and note that $-1$ is a square modulo $101$. The identity $\chi(1/y-1/x)=\chi(x)\chi(y)\chi(y-x)$ then shows that the other six points form a homogeneous six-set in $P_{101}$, a contradiction. Lean checks the identity on all residues and carries out this reduction.
\end{itemize}
On the other side, $f(n)\ge 4$ for $n\ge 7$, $f(n)\ge 5$ for $n\ge 17$, $f(n)\ge 6$ for $n\ge 35$ by Theorem~\ref{thm:six}, and $f(n)\ge 7$ for $n\ge 106$ by Theorem~\ref{thm:seven}. Comparing the two lists gives (i) and (ii). For (iii), $t(17)=3$ and $t(18)=t(19)=t(20)=4$ since $R(4,4)=18$ \cite{GreenwoodGleason}. Also $f(n)=5$ for $17\le n\le 20$, since $\Nge{5}=17$ and $\Nge{6}\ge 21$ \cite{DysonMcKay}.
\end{proof}

\begin{remark}
Lean also contains an independent structural proof of $L_4=16$, that is, of $\Nge{5}=17$, which Dyson and McKay obtained by enumeration. If $\rc(G)\le 4$, then $G$ contains neither an induced $C_k$ with $k\ge 5$, which is $2$-regular, nor an induced $\overline{C_k}$ with $k\ge 5$, which is $(k-3)$-regular. So $G$ is weakly chordal, hence perfect \cite{Hayward}, and $|V(G)|\le\chi(G)\alpha(G)=\omega(G)\alpha(G)\le 16$. Substituting a copy of $P_4$ into each vertex of $P_4$ attains $16$. The formalization proves the required colouring statement directly, via a weakly chordal path lemma and star-cutset decompositions.
\end{remark}

\section{The window $102\le n\le 105$}\label{sec:window}

Throughout this section, $\rc(G)\le 6$. We call sharp triangles and sharp independent triples \emph{sharp triples} and count them together. For a sharp triangle $T$ with pool $A$, the \emph{configuration} of $T$ is the eighteen-vertex set $T\cup A$, and similarly for sharp independent triples in $\overline G$.

\begin{lemma}\label{lem:distinctpools}
A sharp triangle $T$ is determined by its pool $A$: the vertices outside $A$ with no neighbour in $A$ are exactly those of $T$. No sharp independent triple has the same pool as a sharp triangle.
\end{lemma}

\begin{proof}
Let $X$ be the set of vertices outside $A$ with no neighbour in $A$, so $T\subseteq X$. By Theorem~\ref{thm:pools}(a), $A$ contains a six-clique $C$ and an independent five-set $I$. Two non-adjacent vertices of $X$ would extend $I$ to an independent seven-set, so $X$ is a clique. If $|X|\ge 4$, four vertices of $X$ and four vertices of $C$ form two anticomplete four-cliques, a $3$-regular set on eight vertices. So $X=T$.

Suppose a sharp independent triple $J$ had the same pool $A$, taken in $\overline G$. Applying Theorem~\ref{thm:pools}(a) to $\overline G$, the set $A$ would contain a six-clique of $\overline G$, that is, an independent six-set of $G$. But $\alpha(G[A])\le 5$, since an independent set in $A$ extends by a vertex of $T$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:window}]
\emph{Order $102$.} We use the certificate \texttt{cap-six-sharp-102.txt}, with $82$ square blocks, $628$ vectors and $66$ marked terms. Its triangle terms lower the budget from $15$ to $14$, while the remaining marked terms use two unconditional bounds: at most eight vertices miss an induced $C_4$ (their common non-neighbourhood is a forest with $\alpha\le 4$ and $\mu\le 2$, since any cycle would extend the $2$-regular $C_4$, so Lemma~\ref{lem:forest} applies), and at most three vertices miss an induced $3K_2$ (they form an independent set extending by one endpoint of each edge). The maximum score over the $12\,226$ admissible eight-vertex graphs is $-D$ with $D=867\,120\,992\,679\,629/800\,250$. All squares and all marked terms whose budgets hold have nonnegative total. A triangle term at a sharp triple violates its budget by exactly one. By Lemma~\ref{lem:marked}, each marked seven-vertex root through a sharp triple $T$ contributes $-(N-7)=-95$ times its weight.

We bound the total weight $W(T)$ of the marked roots through a fixed sharp triangle $T$; for a sharp independent triple, pass to $\overline G$. Let $A$ be the pool. Let $J_1,J_2,J_3$ be the sets of vertices with exactly one, two, three neighbours in $T$, of sizes $a,b,c$ with $a+b+c=84$, and write $D=J_3$. A root consists of $T$ and four further vertices, and its weight depends only on its isomorphism type. The verifier therefore bounds $W(T)$ through counts of the possible four-vertex patterns, using the following facts.
\begin{itemize}
\item \emph{Edges in the pool.} By Lemma~\ref{lem:sharpshape}, $B$ is one of two nine-vertex forests, with six or seven edges. For each, fix $T$, the forest and one vertex of $C$, and try all $512$ neighbourhoods of that vertex on the forest. The smallest one creating no regular set on seven or more vertices has three vertices. So $e(A)\ge 15+6+6\cdot 3=39$. Each forest vertex sees at most five vertices of $C$, so $e(A)\le 15+45+7=67$.
\item \emph{The common neighbourhood $D$.} Every clique in $D$ extends by $T$, so $D$ is $K_4$-free. By Corollary~\ref{cor:k4freesharp}, $c\le 60$. A vertex of $D$ has at most $17$ neighbours in $D$ by Theorem~\ref{thm:pools}(c), and at most $43$ non-neighbours, since they induce a $K_4$-free graph with $\alpha\le 5$. A non-edge of $D$ has at most $28$ common non-neighbours in $D$, since they induce a $K_4$-free graph with $\alpha\le 4$. So the number of non-edges of $D$ lies between $\binom c2-\lfloor 17c/2\rfloor$ and $v=\min\{\binom c2,\lfloor 43c/2\rfloor\}$, and the number of independent triples is at most $\min\{\binom c3,\lfloor 28v/3\rfloor\}$.
\item \emph{Mixed incidences.} An independent triple of $D$ that sees both ends of an edge of $A$ sees two anticomplete edges, one in $A$ and one in $T$, and these seven vertices are $4$-regular. Hence the common neighbours in $A$ of an independent triple of $D$ are independent, at most five of them. Conversely, the common neighbours in $D$ of an edge of $A$ contain no independent triple and no $K_4$, so they number at most eight because $R(3,4)=9$. A non-edge $xy$ of $A$ forms an independent triple with any $t\in T$. So by Theorem~\ref{thm:pools}(a) in $\overline G$, at most fifteen vertices see all of $x$, $y$ and $t$. This bounds the common neighbours of $x,y$ in $D$ and in the part of $J_1$ attached to $t$.
\item \emph{The one-neighbour class.} Keep only the edges of $G[J_1]$ whose ends have the same neighbour in $T$. Each vertex of $J_1$ has exactly one neighbour in $T$, so every clique of the resulting graph has a common neighbour in $T$. A $K_6$ there would give a seven-clique in $G$, so the graph is $K_6$-free, and it has at most $\lfloor 2a^2/5\rfloor$ edges by Turán's theorem. The number of induced three-vertex paths in $G[J_1]$ is at most $\lfloor a\lfloor(a-1)^2/4\rfloor/2\rfloor$, since summing $d(x)(a-1-d(x))$ counts twice the number of induced three-vertex paths together with induced graphs isomorphic to $K_2\cup K_1$. Fix a vertex of $A$ and let $h$ vertices of $J_1$ see it. The ends of a path that see this vertex while the middle misses it form a non-edge among these $h$ vertices. They induce a graph with $\alpha\le 6$, so Turán's theorem in the complement gives at most $5h^2/12$ such pairs. If all three path vertices have the same neighbour in $T$, the ends lie in one of three classes, each with $\alpha\le 5$ because it misses another vertex of $T$, giving at most $2h^2/5$ pairs. Multiplying by $a-h$ and maximizing over $h$ bounds the paths. For a fixed pair in $A$, at most $\lfloor a^2/4\rfloor$ pairs have one vertex in each of its two exclusive neighbourhoods.
\end{itemize}
Two kinds of roots are handled exactly. If a root has three or four pool vertices, the verifier fixes the known edges inside $C$ and inside $B$ and maximizes the weight over the possible numbers of edges between $C$ and $B$. If such a root also has one vertex outside $A$, it tries all $2^{15}$ neighbourhoods of that vertex in $A$, since one neighbourhood fixes its attachment to every pool triple at once. If a root has two pool vertices and two vertices of $J_1$, the verifier fixes the pool pair and splits each class of $J_1$ with a given neighbour in $T$ into four groups by neighbourhood on the pair. A pair in groups $i\ne j$ occurs $x_ix_j$ times and a pair in one group $\binom{x_i}{2}$ times, where $x_i$ is the group size; when the pool pair is a non-edge, the group seeing both has at most fifteen vertices. The verifier maximizes over the mutual edge, then over the group sizes, and distributes the $a$ vertices among the three classes.

For every other pattern of four vertices, the verifier bounds the ordinary contribution by the maximum ordinary weight times the number of choices. A restricted incidence pattern contributes at most its excess over the ordinary weight times its own count bound. For fixed $(a,b,c)$ the resulting bound is affine in each remaining pair count, so checking the endpoints of their ranges suffices. Maximizing over $a+b+c=84$ gives $W(T)\le 38\,687\,077\,147\,369\,237$. With $H$ sharp triples,
\[
95\cdot 38\,687\,077\,147\,369\,237\cdot H\ \ge\ \binom{102}{8}\cdot D,
\]
so $H\ge 64.653\ldots$, and hence $H\ge 65$.

\emph{Orders $103$ to $105$.} A triple that is sharp after deleting one vertex is already sharp, since fifteen is a universal upper bound. A sharp triple survives exactly the deletions outside its configuration. Suppose every admissible graph of order $n$ has at least $h_n$ sharp triples. Double counting pairs (deleted vertex, surviving sharp triple) in an admissible graph of order $n+1$ gives $(n+1)h_n\le (n+1-18)h_{n+1}$. Rounding up at each step gives $h_{103}\ge 79$, $h_{104}\ge 96$ and $h_{105}\ge 116$. Distinct sharp triples have distinct pools by Lemma~\ref{lem:distinctpools}.

\emph{Disjointness at order $104$.} Deleting any two vertices from an admissible graph of order $104$ leaves at least $65$ sharp triples. So every pair of vertices is avoided by some sharp triple. Suppose the family $\mathcal F$ of sharp triples were intersecting. Fix a pair $\{x,y\}$ and a member avoiding it. Every member containing $x$ and $y$ meets that member in its third vertex, so at most three members contain $\{x,y\}$. Fix a vertex $x$ and a member $F$ avoiding $x$. Every member through $x$ meets $F$ in some vertex $z$ and contains $\{x,z\}$, so at most nine members contain $x$. Every member meets a fixed member $F_0$, so $|\mathcal F|\le 27<96$. Hence two sharp triples are disjoint.

\emph{Incidences at order $105$.} Fix a vertex $v$. At least $h_{104}\ge 96$ sharp triples avoid $v$, since they survive its deletion. Counting incidences with the other $104$ vertices, a triple through $v$ contributes two and a triple avoiding $v$ three, so there are at least $2\cdot 116+96=328>3\cdot 104$ incidences. Hence some vertex other than $v$ lies in at least four sharp triples. Applying this first to an arbitrary $v$ and then to the vertex found gives two such vertices.

\emph{The final assertion.} By Theorem~\ref{thm:pools}(a), each sharp triangle forces a six-clique disjoint from an independent six-set, and the same holds for a sharp independent triple by complementation. So a graph of order $102$ to $105$ with $\rc(G)\le 6$ contains such a pair. For orders at least $106$ use Theorem~\ref{thm:seven}.
\end{proof}

\begin{proposition}\label{prop:105}
In an admissible graph of order $105$, either there are at least $131$ sharp triples or there are two sharp triples each disjoint from the other's configuration.
\end{proposition}

\begin{proof}
Deleting the three vertices of a sharp triple $T$ leaves an admissible graph of order $102$, which has at least $65$ sharp triples. They are sharp in the original graph and their configurations avoid $T$. Draw an arc from $T$ to each of them. If there are at most $130$ sharp triples, then by double counting some triple has at least $65$ incoming arcs and at least $65$ outgoing arcs among at most $129$ others. So some triple is joined to it in both directions.
\end{proof}

\begin{proposition}\label{prop:twosharp}
If two sharp triangles of an admissible graph are anticomplete to each other, their pools share at most six vertices, so the graph has at least $24$ vertices. The $24$-vertex graph $G_{24}$ of Appendix~\ref{app:graphs} attains this.
\end{proposition}

\begin{proof}
Let $T_1,T_2$ be the triangles with pools $A_1,A_2$. Since the triangles are anticomplete, $T_2\subseteq A_1$ and $T_1\subseteq A_2$. The intersection $X=A_1\cap A_2$ consists of the vertices outside $T_1\cup T_2$ that miss both triangles. The two triangles form a $2$-regular six-set. By Lemma~\ref{lem:extension}, $X$ contains no induced cycle, so it is a forest. An independent set in $X$ extends by one vertex of each triangle, so $\alpha(X)\le 4$. An induced matching extends by one edge of each, so $\mu(X)\le 1$. Lemma~\ref{lem:forest} gives $|X|\le 6$, and so $|V(G)|\ge|A_1\cup A_2|=30-|X|\ge 24$. Lean checks that $G_{24}$ has regular cap six and two anticomplete sharp triangles.
\end{proof}

\subsection{Extending the Paley graph}

Closing the window $102\le n\le 105$ from the Ramsey side requires showing $R(6,6)\ge 103$ (and up to $106$); the next proposition shows that no witness can remain close to the Paley graph $P_{101}$.

\begin{proposition}\label{prop:paley}
Let $Z$ be any set of seven vertices of the Paley graph $P_{101}$. Every graph on at least $102$ vertices containing an induced copy of $P_{101}-Z$ has a homogeneous six-set. Hence a graph witnessing $R(6,6)>102$ cannot contain $94$ vertices of $P_{101}$ as an induced subgraph.
\end{proposition}

\begin{proof}
Work in $\mathbb F_{101}$, with edges between elements whose difference is a non-zero square. Consider two induced subgraphs $S$ of $P_{101}$: the $58$ points $\{0,\dots,57\}$, and the $61$ points $\{i^3:0\le i\le 60\}$. Let $G\supseteq S$ have no homogeneous six-set. Each vertex outside $S$ has a neighbourhood word on $S$. Its neighbours contain no five-clique, and its non-neighbours contain no independent five-set. The program \texttt{paley-extensions} enumerates all such words by branching on bits with forced propagation. It finds $24\,899$ and $36\,326$ words respectively.

Call two words \emph{incompatible} if their common neighbours in $S$ contain a four-clique and their common non-neighbours contain an independent four-set. Two exterior vertices with incompatible words form, according to their mutual adjacency, a homogeneous six-set with one of these four-sets. A word may be incompatible with itself. The program partitions the words into $43$ and $40$ classes of pairwise incompatible words, starting a class at the neighbourhood of each omitted Paley point. At most one exterior vertex uses each class. Hence $|V(G)|\le 58+43=101$ and $61+40=101$ respectively. Lean verifies this order bound from the class data.

Affine maps $x\mapsto ux+v$ of $\mathbb F_{101}$ preserve adjacency when $u$ is a square and reverse it otherwise. The hypothesis and the conclusion are invariant under complementation, so the order bound holds for every affine image of either core. Normalize two points of $Z$ to $0$ and $1$. For each of the $\binom{99}{5}=71\,523\,144$ choices of the other five, the program finds an affine image of one of the two omitted sets $\mathbb F_{101}\setminus S$ that contains all of $Z$. Then $P_{101}-Z$ contains an affine image of a verified core, and the order bound applies.
\end{proof}

\subsection{An obstruction for root-invariant certificates}

\begin{proposition}\label{prop:obstruction}
There is an explicit probability distribution $\nu$ on admissible eight-vertex graphs at cap six, closed under complementation, with the following properties. At host order $102$, every square in the $170$ root-invariant blocks with root orders $0,2,4,6$ has nonnegative $\nu$-expectation, and so does every one of the $5820$ marked-triangle terms. Hence no certificate built only from these terms proves $L_6\le 101$. On the other hand, an ordered square test has negative $\nu$-expectation for every host order $N\ge 94$, so $\nu$ is not the eight-vertex sampling distribution of any admissible host of order at least $94$.
\end{proposition}

\begin{proof}
The distribution (\texttt{local-law-102.txt}) assigns positive integer weights to $6118$ representatives and their complements. For a root order $t\in\{0,2,4,6\}$ and $\ell=(8-t)/2$, the expected square of a flag vector $v$ is a positive multiple of $v^{\mathsf T}Mv$. Here $M$ sums the sampling weights over ordered pairs of tails, including overlapping tails. After removing zero rows and columns, fraction-free elimination gives positive leading principal minors in all $170$ blocks. The total rank is $6391$ across $6399$ rows. Of the $5820$ marked types, $5812$ have positive expectation and $8$ have zero expectation.

For the separating test, take the root $ab\cup\{c,d\}$, an edge plus two isolated vertices. Give each exterior pair $xy$ a sign when $y$ sees exactly $c,d$ in the root and $x$ sees exactly one of $c,d$: $+1$ if $x$ sees $d$ and $-1$ if $x$ sees $c$, reversed if $x$ sees exactly one of $a,b$. Exchanging $c$ and $d$ reverses all signs, so the square is well defined. On an eight-vertex sample let $C_j$ be the sum of the products of signs of ordered pairs of tails sharing $j$ vertices. By Lemma~\ref{lem:sampling}, $(N-6)(N-7)C_0+(N-6)C_1+2C_2$ has nonnegative expectation in every host of order $N$. Under $\nu$, before normalization,
\[
(C_0,C_1,C_2)=(-1\,479\,084\,226\,714,\ 86\,042\,609\,578\,696,\ 1\,820\,157\,795\,836\,210).
\]
The resulting quadratic in $N$ is negative for every integer $N\ge 94$.
\end{proof}

\section{Limits of the method}\label{sec:limits}

The next theorem shows that pure sums of squares of low-order tests, without auxiliary marked structural bounds, cannot settle Erdős's questions on windows of linear order.

\begin{theorem}\label{thm:limits}
Let $q=\lceil(r+1)/2\rceil$ and $b_q=2^{-q}\binom{q}{\lfloor q/2\rfloor}$. Consider a nonempty finite family of square tests on $m$-vertex windows, each with root order $t$ and tail order $\ell$ such that $t+2\ell\le m$ and $t+\ell\le r$. Put $h=\min\{\lfloor(r+1)/2\rfloor,\ r+1-t-\ell\}$, and suppose that for each test
\[
2^m\,m\,b_q^{\,h}<\binom{N-t}{\ell}^{-1}.
\]
Then every nonnegative combination of these tests is nonnegative on some admissible $m$-vertex graph of cap at most $r$.
\end{theorem}

\begin{proof}
Let $\Gamma$ be a uniformly random graph on $m$ vertices, and let $E$ be the event that $\rc(\Gamma)>r$. Fix the vertex set and internal edges of one flag. A regular set $S$ of order $s>r$ has at least $h$ vertices outside the flag. Choose $h$ of them, $X$, and expose every edge except those between $X$ and $S\setminus X$. Each vertex of $X$ then receives an independent binomial contribution to its degree in $S$, with at least $q$ trials. Every atom of such a distribution has probability at most $b_q$, since convolving with a fair Bernoulli variable cannot increase the largest atom. Summing over at most $m$ common degrees and at most $2^m$ sets $S$ gives
\[
\Pr(E\mid\text{flag})\le\delta:=2^m\,m\,b_q^{\,h},
\]
uniformly in the flag.

Normalize the local score of a test by sampling the root uniformly, and choose the overlap of two tails as for two independent uniform $\ell$-sets among $N-t$ vertices. Let $X_1,X_2$ be the two signed test values, with $X_i=0$ when the root has the wrong type. Both have second moment $M$. Conditional on the overlap and on the graph induced by the root and the shared vertices, $X_1$ and $X_2$ are independent and identically distributed, so $\mathbb E[X_1X_2]\ge 0$. The tails coincide with probability $p=\binom{N-t}{\ell}^{-1}$, and then $\mathbb E[X_1X_2]=M$, so $\mathbb E[X_1X_2]\ge pM$. On the other hand, $2|X_1X_2|\le X_1^2+X_2^2$, and conditioning on each flag gives $\mathbb E[|X_1X_2|\mathbf 1_E]\le\delta M$. So the expectation of the score over admissible graphs is at least $(p-\delta)M>0$ whenever the test is non-zero. Summing over the family proves the claim. The zero combination is zero everywhere, and admissible graphs exist since $\Pr(E)\le\delta<1$.
\end{proof}

\begin{corollary}\label{cor:limits}
Fix $A\ge 1$ and $\varepsilon>0$. Suppose $r<m\le Ar$ and $\log N=O(r)$. For all sufficiently large $r$, no nonnegative combination of square tests on $m$-vertex windows with root order at most $(1-\varepsilon)r$ and tail order $o(\log r)$ is negative on every admissible $m$-vertex graph.
\end{corollary}

\begin{proof}
By the central binomial estimate $b_q=O(r^{-1/2})$, and $h$ is a positive fraction of $r$. So $\delta\le\exp[-\Omega(r\log r)]$, while $\log(1/p)\le\ell\log N=o(r\log r)$.
\end{proof}

\subsection{Large roots at the critical rate}

Corollary~\ref{cor:limits} requires roots of order at most $(1-\varepsilon)r$. The relevant host orders for Erdős's additive question are near $N=2^{r/2+o(r)}$, the rate of Erdős's lower bound for the diagonal Ramsey numbers, and at that rate a cap drop of the right size would settle the weaker question. A finer count shows that large roots do not help with single-vertex tails there. For $1\le\lambda<2$ put
\[
h(\lambda)=\lambda\log_2\lambda-(\lambda-1)\log_2(\lambda-1),\qquad h(1)=0,
\]
so that $\binom{\lfloor\lambda r\rfloor}{x}\le 2^{h(\lambda)r+o(r)}$ for all $x\ge r$, by the binomial entropy bound.

\begin{theorem}\label{thm:critical}
Fix $A\ge 1$, $1\le\lambda<2$, $\eta>0$ and a function $u(r)=o(r)$. Suppose $r<m\le Ar$, and consider a nonempty finite family of square tests on $m$-vertex windows with root order $t$ and tail order $\ell$ such that $t+2\ell\le m$,
\[
t+\ell\le\lambda r+u(r)\quad\text{and}\quad\log_2\binom{N-t}{\ell}\le\bigl(1-h(\lambda)-\eta\bigr)r
\]
for each test. For all sufficiently large $r$, every nonnegative combination of these tests is nonnegative on some admissible $m$-vertex graph.
\end{theorem}

\begin{proof}
On an admissible sample, every flag that occurs has cap at most $r$. So we may set the coefficient of every flag of cap greater than $r$ to zero without changing any score on an admissible graph. After this truncation, the argument for Theorem~\ref{thm:limits} applies verbatim once we show
\[
\Pr(E\mid\Gamma[V(D)]=D)\le 2^{-(1-h(\lambda))r+o(r)}
\]
uniformly over admissible graphs $D$ on a fixed set of at most $\lambda r+u(r)$ vertices of $[m]$, where $\Gamma$ is uniform on $m$ vertices and $E$ is the event $\rc(\Gamma)>r$. Indeed, the tail-coincidence probability $p=\binom{N-t}{\ell}^{-1}$ is at least $2^{-(1-h(\lambda)-\eta)r}$, which exceeds this bound for large $r$.

Let $S$ be a set of $s>r$ vertices, and let $a=|S\setminus V(D)|$. Since $\rc(D)\le r$, a regular $S$ has $a\ge 1$. We bound the probability that $\Gamma[S]$ is $k$-regular for a fixed $k$, and then sum over at most $m$ values of $k$ and over the sets $S$.

\emph{Case $1\le a\le\sqrt r$.} For $v\in S\cap V(D)$, the degree of $v$ in $\Gamma[S]$ is its degree in $D[S\cap V(D)]$ plus a $\mathrm{Bin}(a,1/2)$ variable, and these variables are independent for distinct $v$, since they use disjoint edge sets. Every atom of $\mathrm{Bin}(a,1/2)$ has probability at most $1/2$, and $|S\cap V(D)|=s-a\ge r+1-\sqrt r$. So the probability is at most $2^{-r+\sqrt r}$. The set $S\cap V(D)$ has at least $r+1-\sqrt r$ elements of a set of at most $\lambda r+u(r)$, so there are at most $2^{h(\lambda)r+o(r)}$ choices, and at most $(m+1)^{\sqrt r}=2^{o(r)}$ choices for $S\setminus V(D)$. This case contributes $2^{-(1-h(\lambda))r+o(r)}$.

\emph{Case $\sqrt r<a\le s/2$.} Now $|S\cap V(D)|\ge s/2$, and the same independent binomial variables have all atoms at most $b_a=O(a^{-1/2})=O(r^{-1/4})$. The probability is at most $O(r^{-1/4})^{s/2}$.

\emph{Case $a>s/2$.} Choose $X\subseteq S\setminus V(D)$ with $|X|=\lfloor s/2\rfloor$ and put $Y=S\setminus X$. Expose every edge except those between $X$ and $Y$. Then the degrees of the vertices of $X$ receive independent $\mathrm{Bin}(|Y|,1/2)$ contributions, whose atoms are $O(r^{-1/2})$. The probability is at most $O(r^{-1/2})^{\lfloor s/2\rfloor}$.

In the last two cases, summing over at most $2^m$ sets $S$, $m$ sizes and $m$ degrees gives $2^{O(r)}r^{-\Omega(r)}=\exp[-\Omega(r\log r)]$, since $r<s\le m\le Ar$. This proves the bound. Finally, admissible $m$-vertex graphs exist, by the same bound for the empty flag.
\end{proof}

\begin{corollary}\label{cor:critical}
Let $N=2^{r/2+o(r)}$ and $r<m\le Ar$. For large $r$, no nonnegative combination of square tests on $m$-vertex windows with single-vertex tails and roots of order at most $11r/10$ is negative on every admissible $m$-vertex graph.
\end{corollary}

\begin{proof}
With $\ell=1$, $\log_2\binom{N-t}{1}\le r/2+o(r)$. Take $\lambda=11/10$. Then $h(\lambda)<1/2$, because $2^{10h(\lambda)}=11^{11}/10^{10}<2^5$ amounts to $11^{11}=285\,311\,670\,611<32\cdot 10^{10}$. Choose $\eta=(1/2-h(\lambda))/2$ and apply Theorem~\ref{thm:critical}.
\end{proof}

Because Case~$1$ is the bottleneck, requiring every flag to have order at most $r+1-a_0$ for a fixed $a_0\ge 1$ forces $a\ge a_0$ for every regular set of order greater than $r$. The largest atom $b_a$ of $\mathrm{Bin}(a,1/2)$ is nonincreasing in $a$, so the first case contributes at most $b_{a_0}^{\,r-o(r)}$. Since $b_3=3/8$ and $\log_2(8/3)>1$, the conditional failure probability is then $2^{-cr}$ with $c>1$. At $N=2^{r/2+o(r)}$, two-vertex tails have coincidence probability $\binom{N-t}{2}^{-1}\ge 2^{-r-o(r)}$. Hence two-vertex tails with roots of order at most $r-4$ also cannot certify a cap bound at the critical rate. Note that these barriers use $G(m,1/2)$ as a witness and apply to pure square tests; they do not rule out certificates strengthened by global marked inequalities such as the pool bounds of Section~\ref{sec:local}, which fail in random graphs at large $N$.

\subsection*{Open problems}
\begin{enumerate}
\item Determine $\Nge{6}\in[21,35]$ and $\Nge{7}\in[30,106]$.
\item Is $f(n)>t(n)$ for $102\le n\le 105$? By Theorem~\ref{thm:window}, it suffices to show that no admissible graph on $102$ vertices at cap six has $65$ sharp triples.
\item Is there a graph of order $102$ with regular cap six? Is $R(6,6)\ge 103$?
\end{enumerate}

\section{Verification}\label{sec:verification}

The data and programs are archived at \cite{Zenodo} and maintained in a public repository. The C++ programs need a C++20 compiler and, for \texttt{verify}, the GMP library. Table~\ref{tab:replay} lists the replay commands and their outputs. Running times on a single core of a cloud virtual machine are recorded in the archive. In the table, options beginning with \texttt{--} are options of \texttt{verify}.

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Command & Result \\
\midrule
Thm.~\ref{thm:six} & \texttt{--edge-pools cap-five-35.txt} & max.\ score $<0$ \\
Thm.~\ref{thm:seven} & \texttt{--cap-six cap-six.txt} & nonnegative classes $3902,8291,612,0$ \\
Thm.~\ref{thm:window} & \texttt{--sharp-triangle cap-six-sharp-102.txt} & $H\ge 65$ \\
Prop.~\ref{prop:trianglefree} & \texttt{triangle-free-six} & maxima $2,5,8,12,15$; none on $18$ \\
Prop.~\ref{prop:obstruction} & \texttt{--local-law}, \texttt{--ordered-law} & PSD; ordered test $<0$ \\
Prop.~\ref{prop:cap5exact} & \texttt{pool-orders} & pools $13$, $14$; hosts $18,18,19$ \\
Prop.~\ref{prop:paley} & \texttt{paley-extensions} & classes $43$, $40$; all $7$-sets covered \\
\bottomrule
\end{tabular}
\caption{Replay of the computations.}\label{tab:replay}
\end{table}

\emph{Independent enumeration.} The local admissible graphs underlie every certificate. We recomputed their numbers with \texttt{geng} from nauty~2.8.8~\cite{nauty}, which generates all graphs on up to eight vertices, together with a separate brute-force evaluation of the regular cap. The counts agree with the verifier at every order:
\[
\begin{array}{c|cccccccc}
n & 1&2&3&4&5&6&7&8\\\hline
\text{all graphs} & 1&2&4&11&34&156&1044&12346\\
\rc\le 5 & 1&2&4&11&34&148&960&10390\\
\rc\le 6 & 1&2&4&11&34&156&1038&12226
\end{array}
\]
The example graphs $G_{15}$, $G_{18}$, $G_{18}'$, $G_{21}$ and $G_{24}$ were also rechecked by exhaustive search over all vertex subsets.

\emph{Lean.} The Lean development uses Lean~4.19.0. The core uses only the standard library, and the analysis package depends on mathlib at a pinned commit. Table~\ref{tab:lean} lists the relevant modules, each prefixed by \texttt{Erdos84Analysis.WeakRamsey} (retaining the repository's original package name).

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}ll@{}}
\toprule
Content & Module \\
\midrule
Sampling, marked and deletion identities; ordered test & \texttt{FlagSquares} \\
Forest bound, triangle pool bound $15$ & \texttt{TrianglePools} \\
Clique transversal (direct proof) & \texttt{CliqueForest} \\
Equality graph $G_{18}$ & \texttt{TriangleFifteen} \\
Four-clique pool bound $11$, $G_{15}$, Corollary~\ref{cor:sharpnbr} & \texttt{FourCliquePool} \\
Pool bounds at cap five, pair-completion criterion & \texttt{MarkedPools} \\
Sharp pool shapes & \texttt{SharpPaths} \\
Cor.~\ref{cor:k4free}, Lem.~\ref{lem:distinctpools}, Prop.~\ref{prop:105}, \ref{prop:twosharp}; incidences & \texttt{SharpMultiplicity} \\
Lem.~\ref{lem:cliquejoin}, minimum-degree reduction, $G_{21}$ & \texttt{CliqueNeighborhood} \\
$G_{24}$ & \texttt{TwoSharpExample} \\
Paley extension order bound & \texttt{PaleyExtensions} \\
Ramsey witnesses $17$, $42$ & \texttt{SmallOrders}, \texttt{FortyTwo} \\
Ramsey witnesses $101$, $204$ & \texttt{Paley101}, \texttt{Projective204} \\
$L_4=16$ & \texttt{ExactFour}, \texttt{CapFourColoring} \\
Gap at $17$--$20$ & \texttt{Twenty}, \texttt{Eighteen} \\
\bottomrule
\end{tabular}
\caption{Lean modules.}\label{tab:lean}
\end{table}

\emph{Trusted base.} For Theorems~\ref{thm:six} and~\ref{thm:seven}, the trusted base consists of the C++ verifier and the Lean kernel. The verifier performs the enumeration of admissible local graphs, which nauty cross-checks, and the exact evaluation of local scores. For Theorem~\ref{thm:six} it also generates the pattern bounds and the edge-pool tests. The Lean development proves that a negative score, or an empty nonnegative layer, implies the theorems. The verifier shares no code with the numerical search that produced the certificates.

We built all twenty modules from a clean checkout with Lean~4.19.0 and mathlib commit \texttt{c44e0c8}. The audit file \texttt{AuditRegularRamseyPaper.lean} walks every theorem declared in these modules, including private ones, $1503$ in total. It confirms that none depends on any axiom other than \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, so none uses \texttt{sorry} or native evaluation.

\emph{Use of AI tools.} AI assistance was used in developing the certificates and the Lean formalizations. All certificates are checked by the exact verifiers described above, and all formal proofs by the Lean kernel.

\appendix

\section{Explicit graphs}\label{app:graphs}

Vertices are numbered from $0$, and each graph is given by its neighbourhood lists.

\emph{$G_{18}$ and $G_{18}'$ (Theorem~\ref{thm:pools}(a)).} $T=\{0,1,2\}$ is a triangle. $C_1=\{3,4,5\}$ and $C_2=\{6,7,8\}$ together form a six-clique. $P_1=9\,10\,11\,12$ and $P_2=13\,14\,15\,16$ are induced paths, and $z=17$. Every vertex of $C_1$ is adjacent to every vertex of $P_1$, and every vertex of $C_2$ to every vertex of $P_2$. There are no other edges in $G_{18}$. The graph $G_{18}'$ adds the edges $17\text{--}14$ and $17\text{--}c$ for $c\in C_2$. In both graphs the pool of $T$ is $\{3,\dots,17\}$.

\emph{$G_{15}$ (Theorem~\ref{thm:pools}(b)).} $Q=\{0,1,2,3\}$ is a four-clique with no other neighbours. The remaining edges are
\[
4\text{--}9,\ 4\text{--}11,\ 4\text{--}13,\ 4\text{--}14,\ 5\text{--}10,\ 5\text{--}12,\ 5\text{--}14,\ 6\text{--}11,\ 7\text{--}12,\ 8\text{--}13,\ 9\text{--}14,\ 11\text{--}13,\ 12\text{--}14.
\]
The pool of $Q$ is $\{4,\dots,14\}$, with eleven vertices.

\emph{$H_{17}$ and $G_{21}$ (Proposition~\ref{prop:trianglefree}, Theorem~\ref{thm:pools}(c)).} The graph $H_{17}$ is triangle-free with $33$ edges, $\alpha(H_{17})=6$ and $\rc(H_{17})=6$. Neighbourhood lists:
{\footnotesize
\begin{align*}
&0{:}\ 6,9,14,15 \quad 1{:}\ 7,10,12,14 \quad 2{:}\ 8,11 \quad 3{:}\ 9,12,13,14 \quad 4{:}\ 10\\
&5{:}\ 11,14,15,16 \quad 6{:}\ 0,12,13,16 \quad 7{:}\ 1,13,15,16 \quad 8{:}\ 2,14,15,16 \quad 9{:}\ 0,3,16\\
&10{:}\ 1,4,13,15,16 \quad 11{:}\ 2,5 \quad 12{:}\ 1,3,6,15 \quad 13{:}\ 3,6,7,10\\
&14{:}\ 0,1,3,5,8 \quad 15{:}\ 0,5,7,8,10,12 \quad 16{:}\ 5,6,7,8,9,10
\end{align*}}
The graph $G_{21}$ adds a four-clique $\{17,18,19,20\}$ adjacent to every vertex of $H_{17}$.

\emph{$G_{24}$ (Proposition~\ref{prop:twosharp}).} The triangles $\{0,4,6\}$ and $\{21,22,23\}$ are anticomplete, with pools $\{2,8,11,\dots,23\}$ and $\{0,\dots,10,14,15,16,17\}$. Neighbourhood lists:
{\footnotesize
\begin{align*}
&0{:}\ 1,3,4,5,6 \quad 1{:}\ 0,3,4,5,6,7,9,10,11,12,18,19 \quad 2{:}\ \text{none} \quad 3{:}\ 0,1,4,5,6,7,9,10,11,12,13,18,19,20\\
&4{:}\ 0,1,3,5,6,7,9,10 \quad 5{:}\ 0,1,3,4,8,12,13,20 \quad 6{:}\ 0,1,3,4 \quad 7{:}\ 1,3,4,9,10,11,14,15,16,17,18\\
&8{:}\ 5,20 \quad 9{:}\ 1,3,4,7,10,11,12,14,15,16,17,19,20 \quad 10{:}\ 1,3,4,7,9,11,13,14,15,16,17,18,19\\
&11{:}\ 1,3,7,9,10,12,13,14,15,16,17,18,19,21 \quad 12{:}\ 1,3,5,9,11,13,14,15,16,17,18,19,21\\
&13{:}\ 3,5,10,11,12,14,15,16,17,18,19,21 \quad 14{:}\ 7,9,10,11,12,13,15 \quad 15{:}\ 7,9,10,11,12,13,14,16\\
&16{:}\ 7,9,10,11,12,13,15,17 \quad 17{:}\ 7,9,10,11,12,13,16 \quad 18{:}\ 1,3,7,10,11,12,13,19,20,21,22,23\\
&19{:}\ 1,3,9,10,11,12,13,18,20,21,22,23 \quad 20{:}\ 3,5,8,9,18,19,21,22 \quad 21{:}\ 11,12,13,18,19,20,22,23\\
&22{:}\ 18,19,20,21,23 \quad 23{:}\ 18,19,21,22
\end{align*}}

\section{Certificate formats}\label{app:formats}

Graphs on $k$ vertices are encoded by their lower-triangular adjacency bits in the order $(1,0),(2,0),(2,1),(3,0),\dots$, read as a binary integer. A certificate begins with the host order $N$, the top window order, and the number of square blocks. Each block begins with six integers: the sample order, root order, tail order, root adjacency code, number of flag types, and number of vectors. One integer per flag type follows for each vector. Flag types are listed in increasing order of edge code, and the verifier reconstructs their orbits. A negative sample order $-8$ marks an ordered block. After the blocks come the marked terms. For \texttt{cap-five-35.txt} these are $32$ records $(k,j,\text{root code},B,\text{weight})$ followed by the three edge-pool tests. Each test gives $u$, a root code, and one row of $53$ integers for each $0\le b\le 6-u$. For the cap-six certificates they are a count followed by pairs (root code, weight), in which the first three root positions form the marked triple. The archive's README documents each file in full, and \texttt{verify.cpp} is the reference parser.


\end{document}